\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.03in]{geometry}
\usepackage{xcolor,graphicx}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}\newcommand{\Z}{\mathbb Z}\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathcal A}\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\id}{\mathbf1}\newcommand{\dd}{\mathrm d}
\newcommand{\var}{\operatorname{Var}}
\title{\bfseries Localized phase symmetries, degenerate vacua,\\and a one-site memory bound in spin chains}
\author{Mark Gladden\\{\small EQP AI}}\date{}
\hypersetup{pdftitle={Localized phase symmetries, degenerate vacua, and a one-site memory bound in spin chains},pdfauthor={Mark Gladden, EQP AI}}
\begin{document}\maketitle
\begin{abstract}
For a bilateral spin chain, consider angles satisfying an expansive integer recurrence modulo one turn. The associated symmetry group has a dense subgroup of phase patterns that decay at both ends. The real homogeneous recurrence has no nonzero mode with this decay. In a spin chain with uniformly bounded integer onsite charges and termwise invariant finite-range interactions, the corresponding onsite rotations converge in operator norm to conserved unitaries. Their phases generate a dense subgroup of the compact recurrence symmetry. We show that a ground state breaking this symmetry has a second zero-energy vector in its own GNS representation; no conclusion about a gap above the entire zero eigenspace is needed or implied. For the recurrence with polynomial \(z^2-3z+1\), the same construction gives an explicit positive lower bound on the infinite-temperature time-averaged autocorrelation of one bulk spin for every fixed finite spin \(S\geq \tfrac12\). The bound uses one Hermitian component of one conserved unitary and does not determine the complete long-time weight.
\end{abstract}
\section{A phase that decays in both directions}
A three-site spin transition changing the charges by \((1,-3,1)\) is invariant under the phase rotation with angles \(\theta_j\) if
\begin{equation}\theta_{j-1}-3\theta_j+\theta_{j+1}=0\pmod {2\pi} .\label{eq:quadratic}\end{equation}
If the equality is read in \(\mathbb R\), each nonzero solution grows toward at least one end of the bilateral chain. If it is read on the circle, there is another possibility. For \(\rho=(3-\sqrt5)/2\), the angles
\begin{equation}\theta_j=-\frac{2\pi}{\sqrt5}\rho^{|j|}\label{eq:angles}\end{equation}
satisfy the real recurrence except at the origin, where the left-hand side equals \(2\pi\). On an integer charge, that discrepancy is invisible. Thus the phase pattern is largest near a chosen \emph{bulk} site and decays in both directions. Its product of onsite rotations belongs to the same norm-completed algebra as local spin observables.

Figure~\ref{fig:phase} shows the corresponding real lift and circle-valued phase. We use this observation twice. First, localized rotations generate enough of the symmetry that a state breaking it must have a locally approximable zero-energy direction distinct from its vacuum. Second, at infinite temperature one such rotation has calculable overlap with a one-site spin. The first statement concerns the kernel of a ground-state Hamiltonian. The second is a lower bound on zero-frequency weight in a different state, the product trace. Neither is an inference from a small finite-chain eigenvalue.

The quadratic profile in \eqref{eq:angles}, in turns rather than radians, is exactly the one printed by Einsiedler and Schmidt~\cite[Example~4.1]{es}. Their Eqs.~(2.10)--(2.13) use its translates to map bounded integer digits to circle coordinates; on integer charge configurations our diagonal unitary exponentiates one such coordinate. Sala, You, Hauschild and Motrunich~\cite[Sec.~IV]{strings} exponentiate weighted occupations to obtain conserved strings in boson and rotor models. They state the integer-source condition following their Eq.~(13); their Eq.~(12) constructs strings attached to an open boundary for outer coefficient \(q\ne1\). Classically, Dhar et al.~\cite[Eq.~(3.3)]{dhar} take inverse-toppling weighted heights modulo one, and Schmidt and Verbitskiy~\cite[Sec.~6.2]{sv} reduce a summable Green convolution modulo one. Their dissipative sandpile theorem is stated in dimension at least two; the sign-reversed one-dimensional kernel here is covered directly by~\cite{es}. Toppling invariance alone says nothing about quantum spin memory.

We use that known bilateral representative in the quantum chain. For \((p,q)=(3,1)\), even on an open interval one may lift two consecutive angles to the reals and propagate the homogeneous recurrence, since both outer coefficients are one. The bulk effect is not an additional independent finite-chain symmetry: \eqref{eq:angles} instead selects a representative small at \emph{both} spatial ends. Its bilateral norm limit yields the same-representation kernel test and the fixed-spin trace estimate below.

Sala, Lehmann, Rakovszky and Pollmann~\cite[Fig.~1(b)]{sala} simulated the same \((3,1)\) move at \(S=10\); neither their relaxation approximation nor their projection onto additive boundary charges upper-bounds the bulk time average. The transverse ground-sector correlations of Hu, Han and Lian~\cite{hu} and the integer-base phases of Lian and Bi~\cite{lianbi} concern a different state or observable. Lehmann et al.~\cite[Sec.~3]{lehmann} prove bulk localization by frozen regions in a different chip-firing model at its smallest nontrivial local dimension. Here the question is whether one localized rotation, obtained from a classical homoclinic generator~\cite{ls}, certifies longitudinal bulk weight in the product trace via a Mazur projection~\cite{mazur,moudgalya}.

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/phase.pdf}
\caption{One localized generator and its powers for the centered quadratic recurrence. (A) The lift in turns, from \eqref{eq:angles}; its real recurrence has one unit of source at the orange site. (B) The plotted points are the site-zero phases of powers \(m=0,\ldots,20\) of this generator, read modulo one. The diamond denotes the identity and the orange square the first power. This finite projection illustrates wrapping, not density of the full group: Lemma~\ref{lem:dense} proves density using the integer span of all translates.}
\label{fig:phase}
\end{figure}

\section{The symmetry and its action}
Let \(\A\) be the quasi-local algebra of a bilateral chain of finite-dimensional matrix algebras: it is the operator-norm closure of their finite tensor products. At site \(j\) fix a self-adjoint charge \(n_j\) of integer spectrum, with \(\sup_j\|n_j\|=N_0<\infty\). A scalar charge offset is immaterial to conjugation. Finite dimension without a uniform charge bound is not enough for the norm estimates below.

Let \(\T=\mathbb R/(2\pi\Z)\), \((T\theta)_j=\theta_{j+1}\), and \(P(z)=\sum_r p_r z^r\ne 0\) have integer Laurent coefficients. Define the closed compact group
\begin{equation}G_P=\{\theta\in\T^\Z:P(T)\theta=0\},\qquad
 (P(T)\theta)_j=\sum_r p_r\theta_{j+r} .\label{eq:group}\end{equation}
For a local observable \(A\) supported on \(X\), set
\begin{equation}\alpha_\theta(A)=
 \Ad\!\left(\prod_{j\in X}e^{i\theta_j n_j}\right)(A),
 \qquad \Ad(V)(A)=VAV^* .\label{eq:alpha}\end{equation}
This extends isometrically to \(\A\); the action on each observable is norm continuous in the product topology, by local approximation. Let \(\Phi\) be a self-adjoint, uniformly bounded interaction of fixed finite range and \(\tau_t\) its infinite-volume dynamics. We assume \(\alpha_\theta(\Phi(X))=\Phi(X)\) for every \(X,\theta\in G_P\), not merely a formal commutator with a divergent extensive charge.

For example, if a local transition has signed charge changes \(d_j\), its phase is \(\sum_j d_j\theta_j\). If \(F(z)=\sum_jd_jz^j=P(z)C(z)\) with integer Laurent \(C=\sum_mc_mz^m\), then this equals \(\sum_m c_m(P(T)\theta)_m=0\) in \(\T\). In particular, for a nonzero algebraic integer \(\lambda\) with monic minimal polynomial \(P\), the local constraint \(F(\lambda)=0\) implies this divisibility (clear the negative powers and divide by the monic polynomial). The results need only \eqref{eq:group} and local invariance, not the converse identification of all symmetries.

\section{From a Green sequence to conserved operators}
We call \(P\) expansive when \(P(z)\ne 0\) throughout \(|z|=1\). The following argument recalls the fundamental homoclinic construction of Lind and Schmidt~\cite[Lemma 4.5]{ls}; it specifies shift and sign conventions for the physical implementation.
\begin{lemma}\label{lem:dense}
For expansive \(P\), the real sequence
\begin{equation}g_j=\frac1{2\pi}\int_0^{2\pi}\frac{e^{ikj}}{P(e^{ik})}\,\dd k
\label{eq:green}\end{equation}
decays exponentially and satisfies \(P(T)g=\delta_0\). The integer span of \(\theta^{(m)}_j=2\pi g_{j-m}\pmod{2\pi}\), \(m\in\Z\), is dense in \(G_P\).
\end{lemma}
\begin{proof}
The coefficients are real by \(k\mapsto -k\); applying \(P(T)\) inside the integral gives \(\delta_{j0}\). On an annulus containing the unit circle, \(1/P\) is analytic. Cauchy's estimates for its Laurent coefficients on a circle of radius smaller than one and a circle of radius larger than one give \(|g_j|\leq C e^{-c|j|}\) for some \(C,c>0\). A translated inverse has integer source \(\delta_m\), which vanishes on reduction modulo one; its phase has both tails tending to zero. This is the meaning of homoclinic here.

For density, let an ambient character specified by finitely supported integers \(f_j\) vanish additively on the translated phases, i.e., \(\exp(i\sum_jf_j\theta_j^{(m)})=1\) for each \(m\). Then \(b_m=\sum_j f_jg_{j-m}\in\Z\), and \(b\in\ell^1(\Z)\), so it is finitely supported. Directly,
\[
 \sum_r p_r b_{m-r}=\sum_jf_j\sum_rp_rg_{j-m+r}=f_m .
\]
Hence \(f=Pb\) as Laurent polynomials; its character is trivial on all of \(G_P\) by \eqref{eq:group}. The closed subgroup generated by the translates and \(G_P\) have the same annihilator in the dual of \(\T^\Z\); compact abelian duality gives equality. Density is in the product topology, not uniform operator-norm density of implementing rotations. If \(P=\pm z^k\), the group is trivial and the statement is vacuous. There is no claim that multiplying a real lift by an arbitrary real number preserves its integer source.
\end{proof}
\begin{proposition}\label{prop:U}
The translated phases have implementers
\begin{equation}
U_m=\lim_{R\to\infty}U_{m,R},\qquad U_{m,R}=\prod_{|j-m|\le R}\exp(2\pi i g_{j-m}n_j)
\label{eq:unitary}\end{equation}
in operator norm in \(\A\). They are fixed by \(\tau_t\), and \(\Ad(U_m)=\alpha_{\theta^{(m)}}\).
\end{proposition}
\begin{proof}
Telescoping the products of norm-one factors gives
\(\|U_m-U_{m,R}\|\leq 2\pi N_0\sum_{|k|>R}|g_k|\): the same bound for two finite cutoffs proves the limit exists, and the adjoints converge as well. On a fixed finite tensor product the conjugation stabilizes at its prescribed finite value. Thus \(U_m\) commutes with every \(\Phi(X)\) by local invariance. Each finite-volume Hamiltonian, a sum of such terms with open boundary, fixes \(U_m\) under evolution. The infinite-volume dynamics is the pointwise norm limit on local observables and, by isometry and approximation, on \(\A\). This proves conservation.
\end{proof}

\section{The vacuum obstruction}
Let \(\omega\) be a ground state with GNS triple \((\pi,\mathcal H,\Omega)\) and nonnegative implementing Hamiltonian \(H_\omega\), normalized by \(H_\omega\Omega=0\). A state breaks \(G_P\) if \(\omega\circ\alpha_\theta\ne\omega\) for some \(\theta\). Neither spatial translation invariance nor a positive excitation gap is assumed.
\begin{theorem}\label{thm:vacuum}
If an expansive recurrence symmetry is broken, then for some \(m\)
\begin{equation}
 \xi_m=(\pi(U_m)-\omega(U_m)\id)\Omega\ne 0,\qquad
 \xi_m\perp\Omega,\qquad H_\omega\xi_m=0 .
\label{eq:second}\end{equation}
In particular a one-dimensional GNS vacuum eigenspace implies invariance under \(G_P\).
\end{theorem}
\begin{proof}
Since \(\tau_t(U_m)=U_m\), \(\exp(itH_\omega)\pi(U_m)\Omega=\pi(U_m)\Omega\) for every \(t\). The centered vector in \eqref{eq:second} is fixed as well, and its squared norm is \(v_m=1-|\omega(U_m)|^2\). If every \(v_m=0\), equality in Cauchy--Schwarz gives \(\pi(U_m)\Omega=\omega(U_m)\Omega\) with \(|\omega(U_m)|=1\). Each \(\Ad(U_m)\) then preserves the vector state, as does the group they generate. Lemma~\ref{lem:dense} and continuity in \eqref{eq:alpha} imply full invariance, a contradiction.
\end{proof}

The vector is created in the \emph{same} representation, not by moving to a disjoint sector. To see the distinction from gaplessness concretely, let \(L_\Phi A=\sum_X[\Phi(X),A]\) on local elements. For \(R\) beyond the interaction range only terms crossing an endpoint contribute to \(L_\Phi U_{m,R}\). The number of such terms is bounded independently of \(R\); restricted to their supports all included onsite rotations differ from the identity by \(O(e^{-cR})\). Thus \(\|L_\Phi U_{m,R}\|=O(e^{-cR})\), while for the translate selected by Theorem~\ref{thm:vacuum}, \(\var_\omega(U_{m,R})\to v_m>0\), where \(\var_\omega(A)=\omega(A^*A)-|\omega(A)|^2\). These cutoffs violate a bound \(\omega(A^*L_\Phi A)\geq\Delta\var_\omega(A)\), \(\Delta>0\), which removes only the direction \(\Omega\). They need not violate any bound after projecting away the \emph{entire} zero eigenspace.

\paragraph{A product vacuum with a visible second direction.}
Use the four digits \(0,1,2,3\) as onsite charges and the centered quadratic recurrence \eqref{eq:quadratic}. Partition the triples \((a,b,c)\) according to \((a-c,b+3c)\), the coefficients left after using \(z^2=3z-1\). In each class take the projector orthogonal to its normalized uniform vector, and sum the blocks to form the local term. Two distinct members differ by \(\pm(1,-3,1)\): with the middle digit changing by three the outer digits must change by one. There are nine pairs (three choices for each increasing outer digit) and 46 singletons. The uniform product vector on all sites is killed by every local term. Its state breaks the full profile rotation, as seen on the site-zero marginal: the uniform one-site vector contains each of four different charges and the angle \(-2\pi/\sqrt5\) is not zero modulo \(2\pi\).

For a truncated phase profile \(t_j=\theta_j\id_{\{|j|\le R\}}\), one pair of triples contributes \(\tfrac1{64}(1-\cos d)\) to the energy of its triple, with \(d=t_{j-1}-3t_j+t_{j+1}\). Indeed its two amplitudes have equal modulus \(1/8\); projection orthogonal to their uniform sum gives half the squared difference. Summing the nine pairs and all centers, only the \emph{four} cutoff defects matter for \(R\ge1\): two have sine square \(\sin^2(\theta_R/2)\), two \(\sin^2(\theta_{R+1}/2)\). The integer source at zero costs nothing. Thus
\[
 E_R=\frac9{16}\{\sin^2(\theta_R/2)+\sin^2(\theta_{R+1}/2)\}.
\]
The squared norm of the centered vector tends to \(1-|\prod_j\tfrac14\sum_{n=0}^3 e^{in\theta_j}|^2\), approximately \(0.999583\). The exponentially small energies of the cutoffs describe convergence to \eqref{eq:second}, not a sequence of eigenvalues in the positive band.

\section{A strictly positive bulk time-average at fixed spin}
Specialize to one spin \(S\in\{\tfrac12,1,\tfrac32,\ldots\}\) at every site, with \(s_j\) the diagonal spin component of spectrum \(-S,-S+1,\ldots,S\). In the setup above use \(n_j=s_j+S\id\). For the explicit summable lift \eqref{eq:angles}, using \(s_j\) instead changes the implementer only by the convergent scalar \(\exp(-iS\sum_j\theta_j)\). In particular the centered-spin product
\[
 U=\prod_j e^{i\theta_j s_j},\qquad Y=(U-U^*)/(2i)
\]
is conserved for integer and half-integer spins alike. The use of a fixed lift matters for half-integer spins; the adjoint action has no such ambiguity.

Let \(\tau\) denote the infinite-temperature normalized product trace, \(D=2S+1\), and \(\sigma_S^2=\tau(s_0^2)=S(S+1)/3\). Denote the one-site characteristic function and its continuous extension by
\begin{equation}
 f_D(t)=\frac1D\sum_{x=-S}^{S} e^{itx}
       =\frac{\sin(Dt/2)}{D\sin(t/2)} .
\label{eq:fd}\end{equation}
\begin{theorem}\label{thm:memory}
For the bilateral chain with exact \(G_{z^2-3z+1}\)-invariant interaction as above, the normalized time-average obeys
\begin{align}
 \lim_{T\to\infty}\frac1{T\sigma_S^2}\int_0^T\tau(\tau_t(s_0)s_0)\,\dd t
 &\ \geq M_S=\frac{a_S^2}{b_S\sigma_S^2}>0,\label{eq:mazur}\\
 a_S&=-f_D'(\theta_0)\prod_{j\ne0}f_D(\theta_j),\qquad
 b_S=\tfrac12\Big(1-\prod_j f_D(2\theta_j)\Big).\notag
\end{align}
The inequality is for each fixed finite \(S\). It does not state equality or a positive bound uniform in \(S\).
\end{theorem}
\begin{proof}
For \(j\ne0\), \eqref{eq:angles} solves the real homogeneous centered recurrence since \(\rho+\rho^{-1}=3\); at \(j=0\) it gives \(2\pi\). The centered Laurent operator differs from \(P(T)\) by an invertible shift, so \(\theta\) lies in the required group. Proposition~\ref{prop:U} yields conservation. In the Hilbert space \(L^2(\A,\tau)\), dynamics acts unitarily (the normalized trace is invariant). The mean ergodic theorem identifies the unnormalized time-average as \(\|\Pi s_0\|_2^2\), where \(\Pi\) is projection onto the invariant subspace. The vector \(Y\) is invariant. Projection onto its span gives the lower bound \(|\tau(s_0Y)|^2/\tau(Y^2)\) when \(Y\ne0\) in this Hilbert space. Factorization of the trace, first on finite products and then by norm convergence, gives \(\tau(s_0Y)=a_S\), by differentiating the finite one-site trace; \(f_D'\) is real and odd. Expanding \(Y^2\) gives \(\tau(Y^2)=b_S\).

It remains to exclude an exact cancellation, which is important for large but finite spins. All \(g_j=-\rho^{|j|}/\sqrt5\) are irrational: their conjugates in \(\mathbb Q(\sqrt5)\) are positive, whereas \(g_j<0\). Hence \(Dg_j\) is not an integer and \(f_D(\theta_j)\ne0\). Their product away from zero converges to a nonzero number: its tail tends to one factorwise, and \(|1-f_D(t)|\leq \sigma_S^2 t^2/2\) follows by averaging \(1-\cos(tx)\). The squared angles are summable. The doubled-angle product also converges; the trace expectation of \(Y\) itself is zero by spin reflection. To show \(f_D'(\theta_0)\ne0\), put \(w=e^{i\theta_0}\). By the finite sum in \eqref{eq:fd}, a vanishing derivative would give
\[
 \sum_{k=0}^{D-1}(2k-(D-1))w^k=0 .
\]
This is a nonzero integer polynomial for \(D\ge2\). But \(w=\exp(-2\pi i/\sqrt5)\) is the value \((-1)^{-2/\sqrt5}\) taken with logarithm \(i\pi\), transcendental by the Gelfond--Schneider theorem~\cite{gs}. Consequently \(a_S\ne0\). Cauchy--Schwarz gives \(b_S\geq |a_S|^2/\sigma_S^2>0\), validating the projection.
\end{proof}

\paragraph{Size of the certificate.}
Figure~\ref{fig:memory} shows nine fixed-spin evaluations, and Table~\ref{tab:numbers} reports selected values of the right-hand side of \eqref{eq:mazur}; no dynamics were simulated. For cutoff \(|j|\le K\), the omitted trace product differs from one by at most
\(\sigma_S^2\theta_0^2\rho^{2(K+1)}/(1-\rho^2)\), by the cosine estimate above and telescoping factors of modulus at most one. For the doubled angle multiply this error bound by four. The values shown use \(K=180\) at 100-digit working precision; checks at \(K=220\) and 160 digits give the same displayed values for \(S=3/2,10\). The elementary move \((1,-3,1)\) changes the middle charge by three, so it acts nontrivially only for \(S\ge 3/2\). The bound below that threshold is still valid; it does not establish nontrivial dynamics from that move.

\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/memory.pdf}
\caption{Evaluation of the lower bound \(M_S\) in \eqref{eq:mazur} at nine fixed spins (one conserved observable, power one, cutoff \(K=180\)). Open markers indicate spins below the four-level threshold for the elementary carry. The dots are numerical evaluations of the proven bound, not measured autocorrelations or exact plateaus. Finite-ring controls are not used in this plot or as proof of the infinite-chain result.}
\label{fig:memory}
\end{figure}

\begin{table}[htbp]\centering
\begin{tabular}{@{}rr@{\qquad}rr@{}}\toprule
Spin \(S\)&Normalized bound \(M_S\)&Cutoff \(R\)&Product-vacuum energy \(E_R\)\\\midrule
\(3/2\)&\(4.58272\times10^{-3}\)&1&\(1.70335\times10^{-1}\)\\
2&\(5.23889\times10^{-5}\)&4&\(5.76342\times10^{-4}\)\\
5&\(7.33586\times10^{-9}\)&12&\(1.18356\times10^{-10}\)\\
10&\(2.05094\times10^{-11}\)&32&\(2.26037\times10^{-27}\)\\
20&\(5.14277\times10^{-28}\)&---&---\\\bottomrule\end{tabular}
\caption{Two independent evaluations for the centered quadratic recurrence. Left: normalized one-site lower bound in the infinite-temperature trace. Right: energies of cutoffs in the four-level product ground state. Rows do not pair a spin with a cutoff.}\label{tab:numbers}
\end{table}

\section{What the two tests distinguish}
A real homogeneous mode and a compact homoclinic mode solve different equations. The latter may have an integer source and yet be an exact microscopic symmetry, enforced by the local terms rather than by special dynamics. This is why a bilateral bulk rotation is available even when additive exponential weights would be natural at an edge. The ground-state theorem needs no positive spectral gap and does not rule one out above a degenerate kernel. The trace theorem gives a lower bound on a Ces\`aro average, not a pointwise floor on a correlation function. Its very small value at \(S=10\) is compatible with a long interval of apparent relaxation. Exact symmetry and the order of limits, with spin fixed, are essential. We do not infer a transport exponent, a localized phase, or a quantum information storage capacity.

The unweighted trace products have direct precedents. Lind and Schmidt~\cite[Prop.~7.2]{lsbern} factor the Fourier coefficients of independent digits under homoclinic coding and note that the formula extends to summable inverses. Their Sec.~8 singles out the irrational inverse coordinates of \(3-T-T^{-1}\). Hayes~\cite[Thm.~3.6(i)]{hayes} gives the product for centered real digit laws of finite second moment, including the half-integer spin alphabets here. In the square-lattice sandpile, Hough, Jerison and Levine~\cite[Lemma~14, Eq.~(91)]{hjl} conserve a harmonic-mod-one pairing under stabilization and factor its character expectation for independent heights. None of these unweighted products tests a specified spin. Theorem~\ref{thm:memory} uses the \emph{first power} of the conserved rotation centered at the observed site: the spin insertion differentiates one factor, and the proof rules out cancellation there for every fixed finite spin. The separate ground-state test applies standard GNS covariance and centering~\cite[Eqs.~(A.5), (A.7)]{tasaki} to those conserved rotations.

\paragraph{AI disclosure.}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}